\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,tikz}
\usepackage[left=0.99in,right=0.99in,top=0.97in,bottom=0.92in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152D41}
\definecolor{sea}{HTML}{006C67}
\definecolor{sky}{HTML}{EDF6F4}
\definecolor{rust}{HTML}{AF4A24}
\definecolor{grayink}{HTML}{43596A}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Optical radius and mode stability in relativistic stars},pdfauthor={Aiden Smith}}
\newcommand{\hd}[2]{\clearpage\phantomsection\pdfbookmark[1]{#2}{head#1}%
{\sffamily\bfseries\color{sea}\small #1\par}
{\sffamily\bfseries\color{ink}\fontsize{19}{22}\selectfont #2\par}\vspace{2pt}}
\newcommand{\subh}[1]{\par\vspace{3pt}{\sffamily\bfseries\color{sea}\large #1}\par\nobreak}
\newcommand{\focus}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\colorbox{sky}{\parbox{\dimexpr\linewidth-18pt\relax}{\color{ink}#1}}\endgroup\par}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\varepsilon}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\calE}{\mathcal E}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\calI}{\mathcal I}
\newcommand{\calR}{\mathcal R}

\newcommand{\trr}{\mathsf T}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{\texttt{#1}}}
\newcommand{\bref}[3]{\bibitem{#1} #2\ \ar{#3}.}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{5pt}
\thispagestyle{empty}
\pdfbookmark[0]{Optical radius and mode stability}{title}
{\sffamily\small\bfseries\color{sea}MATHEMATICAL RELATIVITY \hfill 2 JANUARY 2027\par}
\vspace{8pt}
{\sffamily\bfseries\fontsize{24}{28}\selectfont Optical radius and mode stability\\in relativistic stars\par}
\vspace{4pt}
{\large Aiden Smith\par}
\medskip
\textbf{Abstract.}
For a static spherical star, the optical radius $L$ is the light travel
time from its center to its surface in time normalized at infinity.
For regular isotropic perfect fluids satisfying $0\le p\le\rho$, with
causal adiabatic response and nonnegative radial pulsation form,
we prove $L<6.99R$ without density monotonicity. Finite
balls of one radially graded elastic material have $L/R\to\infty$ at fixed
$M/R=4001/12002$. Their density decreases, the dominant energy condition
holds and the material wave speeds are strictly causal in all directions.
We exclude regular, isolated exponentially growing linear modes of the
coupled Einstein and elastic equations at every angular degree.
The proof includes the free surface and vacuum exterior. For these same
equilibria we also derive a necessary tangential speed and rule out a
radially stable homogeneous replacement with flat reference metric.

\subh{What the clock measures}
In units $G=c=1$, write the metric of a static spherical star as
\begin{equation}
 \dd s^2=-A^2\dd t^2+f^{-1}\dd r^2+r^2\dd\Omega^2,\qquad
 f=1-2m/r,\qquad L=\int_0^R\frac{\dd r}{A\sqrt f}.
 \label{clock}
\end{equation}
Here $r$ is the areal radius, $M=m(R)$ and the exterior is Schwarzschild,
with $t$ normalized at infinity. A radial null ray crossing the center between
antipodal surface points takes Killing time $2L$. A surface clock measures
$2A(R)L$ for the corresponding round trip from the surface to a central
reflector and back, assuming ideal propagation. This gives an operational
meaning to the integral independently of how one synchronizes clocks inside.

\focus{\textbf{Main result.} The elastic sequence has unbounded $L/R$
even under linear mode stability. Each surface lies just inside the
exterior photon sphere, at $R/M=2+4000/4001<3$. The claim concerns
isolated growing modes as specified in Section 9.}

The delay accumulates where $A$ is proportional to $r/R$ up to bounded
factors. Each doubling in radius then adds a comparable amount to $L/R$.
Sections 3--8 construct the stars and test radial stability. Sections
9--17 treat the nonspherical problem. Sections 18--21 ask what the
equilibrium requires of the material. Appendix A tests the surface
locally. Appendix B gives the independent perfect-fluid bound.

\hd{02}{What is known and what must be proved}
\subh{A long light path alone is easy to obtain}
A regular example is already implicit in Casadio et al.~\cite{cas}, equations
(28)--(36). In our notation their tangentially supported solution has
\[
 A^2=\frac{a^2+r^2}{a^2+3R^2},\qquad
 f=\frac{a^2+r^2}{a^2+3r^2},\qquad
 p_r=0,\qquad \frac{p_t}{\rho}=\frac{r^2}{2(a^2+r^2)}.
\]
Substitution in \eqref{clock} gives $L/R=3\log(R/a)+O(1)$ as $R/a\to\infty$.
This sequence approaches $R=3M$ from above. An interpretation by freely
orbiting massive particles encounters the radial shell stability condition
$m/r<1/6$ for zero cosmological constant \cite[eq.~(29)]{gair}.
The outer layers violate it.

Jusufi and Lobo \cite{jl} explicitly obtain logarithmic and power-law delays in regularized JMN models while leaving the matter dynamics open. Related effects include long optical cylinders in fluid
models with unstable branches \cite{krs}, and the divergent travel time in
singular JMN-1 geometries \cite[eq.~(15)]{shaikh}. At fixed $M,R$ the
constant-density comparison in \cite[eqs.~(16)--(18)]{uv} gives a lower
travel-time bound. Hod's upper estimate
\cite[eqs.~(27), (33)]{hod} uses a bound on $4\pi R^2\rho_{\max}$.
That quantity diverges here.

\subh{The stress response is decisive}
Anisotropic stability depends on how the stresses change \cite{dev,rap}.
Relativistic elasticity supplies a covariant way to specify those changes
\cite{beig,ksz,review}. Causal, radially stable elastic stars inside the
Schwarzschild photon sphere have been studied before \cite{elastic,scale}.
Rescaling a single dimensionless geometry preserves $L/R$. Our sequence
changes the ratio of the surface radius to a fixed material length.

A particularly close restriction appears in Maciejewski's preprint
\cite{mac}. In a free elastic annulus with $p_r=0$ in equilibrium and
constant $p_t/\rho>1/2$, the trial displacement with zero radial strain
gives an instability. Section 6 recovers its sign directly. Our ratio crosses
$1/2$ repeatedly. Stresses transmit forces between adjacent regions, and
the only free surface is at the outer cut.

\subh{Scope of the comparison}
Throughout, a regular center has finite density, $f(0)=1$ and $A(0)>0$.
There is no horizon, thin shell, dissipative flux or independently moving
internal interface. Causality concerns the principal wave speeds near
equilibrium. The radial test uses the coupled energy at fixed labels. The global mode test includes both parities. The material may vary with the label.

\hd{03}{A sequence at fixed compactness}
Fix a length $a>0$ once for the entire sequence. Use a dot for
$\dd/\dd\log r$ throughout the static calculations. Introduce
\begin{align}
 x&=\frac{r^2}{a^2+r^2},\qquad \tau=1-x,\qquad
 \theta=\log(1+r^2/a^2),\qquad \ee=10^{-3},\nonumber\\
 P(\theta)&=2\sin\theta-2\cos\theta,\quad
 G=1+\ee P,\quad H=xG,\quad D=1+2H . \label{profile}
\end{align}
Thus $\dot x=2x\tau$, $\dot\theta=2x$ and $0\le H\le1.003$.
Write $P_\theta=\dd P/\dd\theta$ and $F(\theta)=\sin\theta+\cos\theta$.
For any cut $R$, take
\begin{equation}
 m=\frac{rH}{D},\quad f=\frac1D,\quad
 A=\frac{1}{\sqrt{D_R}}\sqrt{\frac{a^2+r^2}{a^2+R^2}}\,
        \exp\{\ee[F(\theta_R)-F(\theta)]\}.
 \label{metric}
\end{equation}
Subscripts $R$ denote evaluation at the surface. Direct differentiation gives
$\dot A/A=H$. The unmodulated geometry ($\ee=0$) is the one on page 2.

\subh{Equilibrium and decreasing density}
The spherical static equations are
\[
 m'=4\pi r^2\rho,\qquad
 H=\frac{m/r+4\pi r^2p_r}{f},\qquad
 \dot p_r=-(\rho+p_r)H+2(p_t-p_r).
\]
Here and below primes on radial functions denote $\dd/\dd r$.
They give the solution
\begin{equation}
 p_r=0,\qquad p_t=q\rho,\quad q=H/2,\qquad
 \rho=\frac{N}{4\pi(a^2+r^2)D^2},\qquad
 N=3G+2\ee x(GP+P_\theta).
 \label{density}
\end{equation}
Indeed $m'=(HD+\dot H)/D^2=xN/D^2$.
The center is regular, with $\rho(0)=3(1-2\ee)/(4\pi a^2)$ and
$p_t=O(r^2)$. The principal stresses obey $0\le p_i\le0.5015\rho$.

To check monotonicity use $|P|,|P_\theta|,|P_{\theta\theta}|\le3$. Then
$|N-3|\le22\ee$ and
\[
 \dot N=6\ee xP_\theta+4\ee x\tau(GP+P_\theta)
      +4\ee x^2(\ee P_\theta P+GP_\theta+P_{\theta\theta}).
\]
Since $\tau+x=1$, $|\dot N|\le43\ee x$ and $|\dot N/N|\le15\ee x$.
Now $\dot H=2x\tau G+2\ee x^2P_\theta\ge-6\ee x^2$, whence
\[
 \frac{\dot\rho}{\rho}=\frac{\dot N}N-2x-\frac{4\dot H}{D}
 \le (-2+39\ee)x<0\qquad(r>0).
\]
At $R$, the lapse, $f$ and $A'/A$ match their exterior values. Thus the
induced metric and extrinsic curvature agree. Density and tangential stress
may jump to zero. Normal traction vanishes without a surface layer.

\hd{03 continued}{Why the optical radius diverges}
\subh{Where the stars end}
For each integer $j\ge2$, choose the cut $R=R_j$ with $H_R=1+\ee/4$ in
\begin{equation}
 2\pi j+\arccos(4/5)\ \le\ \theta_R\
 \le\ 2\pi j+\arccos(3/5). \label{cut}
\end{equation}
At the endpoints $P$ takes the values $-2/5$ and $2/5$.
Since $\tau=e^{-\theta}<10^{-5}$ there, $H$ crosses the target.
It is strictly increasing on this interval. Hence the cuts are unique there,
$R_j/a\to\infty$ and
\[
 \frac{M_j}{R_j}=\frac{4001}{12002},\qquad
 \frac35\le\cos\theta_R\le\frac45 .
\]
The lower bound on the cosine will also fix the sign of a boundary term.
Only the extent of the material ball and the normalization of time change.

\subh{A geometric estimate}
Equation \eqref{metric} gives the following bounds without a ray-tracing
approximation. Put $Y=\arsinh(R/a)$ and $b=\sqrt{D_R(1+a^2/R^2)}$.
Then
\begin{equation}
 b\,e^{-2\sqrt2\ee}Y\ \le\ \frac{L}{R}\
 \le\ b\sqrt{3.006}\,e^{2\sqrt2\ee}Y .
 \label{length}
\end{equation}
Indeed $\dd r/\sqrt{a^2+r^2}=\dd\arsinh(r/a)$, $1\le D\le3.006$
and $|F|\le\sqrt2$. Thus $L/R$ grows logarithmically along the sequence
while $f$ stays above $1/3.006$. The lapse is positive in each star and
becomes small in its core as $R/a$ increases.

\begin{center}
\begin{tikzpicture}[x=.56cm,y=.048cm,font=\sffamily\footnotesize]
\foreach \y in {0,20,40,60,80,100,120}{
 \draw[ink!15] (0,\y)--(17,\y);
 \node[left,grayink] at (0,\y){\y};}
\foreach \x in {0,4,8,12,16}{\node[below,grayink] at (\x,0){\x};}
\draw[grayink] (0,120)--(0,0)--(17,0);
\draw[rust,dashed,thick] (0,7)--(17,7);
\node[rust,anchor=west] at (17,7){$7$};
\draw[sea,line width=1.2pt] (2.91863,21.05536)--(4.28289,30.46687)--(5.64727,39.87917)--(7.01165,49.29147)--(11.10478,77.52836)--(16.56228,115.17755);
\foreach \x/\y in {2.91863/21.05536,4.28289/30.46687,5.64727/39.87917,7.01165/49.29147,11.10478/77.52836,16.56228/115.17755}{
\fill[sea] (\x,\y) circle (2.2pt);}
\node[rotate=90] at (-1.55,60){Optical radius $L/R$};
\node[below] at (8.5,-11){$\log_{10}(R/a)$};
\end{tikzpicture}
\end{center}
{\small\textbf{Figure 1.} Quadrature at cuts $j=2,3,4,5,8,12$. Lines guide
the eye. The dashed level is the rounded fluid bound. The first point has
$R/a\simeq829.14$ and $L/R\simeq21.06$. Inequality \eqref{length}
establishes divergence independently of these values.}

\hd{04}{One elastic material for every cut}
\subh{What is fixed when a shell moves}
Choose three scalar material coordinates $X^I$ of rank three with timelike
common kernel. Their values label matter and move with it \cite{beig}.
In equilibrium take $X=r n$, where $n$ is the radial unit vector in material
Cartesian coordinates. In the following material functions the argument
is $s=|X|$, held fixed upon displacement. Use the profiles
$H(s),D(s),q(s),\rho(s)$ of \eqref{profile}--\eqref{density}. No such
coefficient depends on $R$ or on the instantaneous gravitational potential.

Let $n=X/s$, $\gamma=I+2Hnn^\trr$ and define the normalized inverse
strain metric and strain by
\[
 C^{IJ}=g^{ab}\partial_aX^I\partial_bX^J,\qquad
 B=\gamma^{1/2} C\gamma^{1/2},\qquad E=(B-I)/2 .
\]
At rest in \eqref{metric}, $C=\gamma^{-1}$ and $E=0$. In a frame with first
axis $n$, write $h=E_{11}$, $v=(E_{21},E_{31})^\trr$, $J=(E_{ij})_{i,j=2,3}$
and $j=\Tr J$. Define
\begin{align}
 k&=4/5,\quad d=1+q,\quad
 \mu=(2/5-\ee/2)(1-H)^2+\ee/2,\nonumber\\
 \ell&=d-\mu/2,\quad K=\ell-\mu,\quad S=(k+\ell-1-3d)/4 .
 \label{moduli}
\end{align}
Use the matter action $-\int_{\{|X|<R\}}\calE\sqrt{-g}\,\dd^4x$, where
the local stored energy is
\begin{equation}
\begin{split}
 \calE/\rho={}&1+h+dj+\tfrac12(k-1)h^2+d h j\\
       &+\tfrac12(d+2K-\ell)j^2+(\mu-d)\Tr(J^2)+2S\,v^\trr v.
\end{split}\label{energy}
\end{equation}
This local law defines the material on a neighborhood of $E=0$. Its stiffness and equilibrium stress vary with the material radius. It makes no assumption about a
relaxed homogeneous state or about the large-strain response.

\subh{Regularity and force balance}
In terms of $T=\Tr E$ and $W=n^\trr E^2n$, \eqref{energy} becomes
\[
 1+dT-qh+\tfrac12(d+2K-\ell)T^2+(\mu-d)\Tr(E^2)
       +(\ell-2K)hT+2(d+S-\mu)W.
\]
The $h^2$ term cancels. Each coefficient involving $n$ vanishes at least
as $s^2$, so the apparent axis singularity is removable in Cartesian
coordinates. The same holds for $\gamma^{1/2}=I+(\sqrt D-1)nn^\trr$.
Thus the law is analytic through the center.

Metric variation gives
$T_{ab}=2\calE_{,C^{IJ}}\partial_aX^I\partial_bX^J-\calE g_{ab}$.
At $E=0$ the three spatial stresses are $(0,q\rho,q\rho)$. Diffeomorphism invariance makes the
divergence of $T$ a linear combination of the gradients of $X^I$ with
the material Euler equations as coefficients. Rank three and conservation
therefore give the bulk equations. The free boundary requires zero traction,
which holds on every cut.

\hd{05}{Causality in all propagation directions}
A pressure gradient along an equilibrium sequence is insufficient to
determine signal speeds. We compute the full plane-wave problem from
\eqref{energy}. Work in an orthonormal frame at rest with the matter and
freeze coefficients. Normalize material perturbations by $\gamma^{1/2}$.
For a spatial unit wave vector $b$, polarization $u$ and phase speed $v_*$,
the first and second strain coefficients along a rank-one variation are
\[
 E_1=(ub^\trr+bu^\trr)/2,\qquad E_2=(1-v_*^2)uu^\trr/2 .
\]
These follow by expanding the two gradients in $C^{IJ}$. Derivatives of
the label-dependent coefficients are lower order. Substituting
$E=\lambda E_1+\lambda^2 E_2$ into $\calE/\rho$, the quadratic coefficient
is $u^\trr(Q-v_*^2 I_m)u/2$.

Rotational symmetry in the tangent plane permits $b=(\alpha,\beta,0)$.
Write $X_1=\alpha^2$, $X_2=\beta^2$, $c=1+S$, $g_*=c+q$. Then
\begin{equation}
 I_m=\diag(1,d,d),\qquad
 Q=\begin{pmatrix}
 kX_1+cX_2 &g_*\alpha\beta&0\\
 g_*\alpha\beta&g_*X_1+\ell X_2&0\\
 0&0&g_*X_1+\mu X_2
 \end{pmatrix}.
 \label{acoustic}
\end{equation}
The metric equations in wave gauge have the light cone as their principal
cone. The stress has only first derivatives of the labels and the material
equations have only first derivatives of the metric, so these second-order
principal blocks separate.

\subh{A uniform gap on both sides}
We show $0<Q<I_m$ as quadratic forms. For $0\le H\le1.003$,
\[
 \ee/2\le\mu\le0.4,\quad 0.8\le\ell<d,\quad
 c=0.45-H/4-\mu/8,\quad 0.14<c\le0.45,\quad 0<g_*<0.71.
\]
All diagonal entries of both matrices $Q$ and $I_m-Q$ are positive.
In each upper $2\times2$ determinant the coefficients of $X_1^2,X_2^2$
are positive products. The mixed coefficients, respectively, are
\begin{align*}
 k\ell+c g_*-g_*^2 &= k\ell-qg_*>0,\\
 (1-k)(d-\ell)+(1-c)^2-g_*^2
 &= (1-k)\mu/2+d(0.1+\mu/4)>0 .
\end{align*}
This proves strict inequalities for every direction, including oblique
incidence. Compactness of the parameter interval and the sphere gives
uniform margins across all the stars and, by continuity, a neighborhood
of each equilibrium. Positive inertia gives a complete set of polarizations.

For fixed polarization the frequency is the square root of a positive
quadratic form in the wave vector divided by the inertia norm. Its gradient
has norm below one by the same matrix bound. Differentiating a simple
eigenvalue holds the normalized polarization fixed to first order, so the
same conclusion holds for group velocities on smooth branches.

\hd{06}{The coupled radial equations}
Use comoving labels and let $\calR(t,r)=r+\xi(t,r)$ be the perturbed
areal radius. All variations $\Delta$ below are at fixed label.
The proper radial velocity is $U=\dd\calR/\dd t_{\rm proper}$, and
$\Gamma^2=1-2m/\calR+U^2$. The proper thickness of a shell is
$\calR'\dd r/\Gamma$. Stress-energy conservation and the spherical Einstein
equations with zero heat flux give \cite[eq.~(16)]{herrera}
\begin{align}
 m'&=4\pi\calR^2\rho\,\calR',\qquad
 \frac{\dd m}{\dd t_{\rm proper}}=-4\pi \calR^2p_r U,\nonumber\\
 \frac{\dd U}{\dd t_{\rm proper}}
 &= -\frac{m}{\calR^2}-4\pi\calR p_r
 +\frac{\Gamma^2}{\rho+p_r}
 \left[-\frac{p_r'}{\calR'}+\frac{2(p_t-p_r)}{\calR}\right].
 \label{motion}
\end{align}
Here $\rho,p_r,p_t,m$ refer to the moving solution.
In the remaining formulas unvaried quantities refer to equilibrium.

\subh{Changing the stress, including the metric}
Set $y=\xi/r$. The logarithmic extension of each tangent direction is $y$
to first order. The radial extension from the shell thickness is
\[
 u=\xi'-Hy+\frac{\Delta m}{rf}.
\]
For diagonal changes let $n_i=\sqrt{B_{ii}}$ be inverse stretches.
Then $p_i=\partial\calE/\partial\log n_i-\calE$ and
$\Delta\log n_i=(-u,-y,-y)_i$. The Jacobian of the pressures with respect to $\log n_i$,
divided by $\rho$, follows from \eqref{energy} and equals
\[
 \begin{pmatrix} k&0&0\\ q&\ell&\ell-2\mu\\q&\ell-2\mu&\ell\end{pmatrix}.
\]
In particular
\begin{equation}
 \Delta\rho=-\rho(u+2dy),\qquad
 \Delta p_r=-k\rho u,\qquad \Delta p_t=-\rho(qu+2Ky).
 \label{deltas}
\end{equation}
The varied mass constraint is
$(\Delta m)'=4\pi r^2[\Delta\rho+\rho(2y+\xi')]$.
Substitution cancels all terms except
$(\Delta m)'=-4\pi r\rho\,\Delta m/f$.
Regularity gives $\Delta m(0)=0$, hence $\Delta m=0$. In particular
there is no first-order change of exterior mass. We now have
$u=\dot y+(1-H)y$.

\subh{Linear acceleration}
Use $\Delta\Gamma^2=2fHy$ and $A^{-2}\partial_t^2\xi$ for the variation
of proper acceleration. Variation of \eqref{motion} gives, with
$B_0=4\pi r^2\rho/f$,
\begin{equation}
 \frac{\rho}{fA^2}\partial_t^2\xi=-(\Delta p_r)'
 -\frac{2+H+B_0}{r}\Delta p_r
 +\frac{\rho H(1+2H)y+2(\Delta p_t-q\Delta\rho)}{r}.
 \label{linear}
\end{equation}
In particular the last numerator includes the change in the gravitational
force. Displacements here are perturbations of a self-gravitating body.

\hd{06 continued}{Why radial stability is possible}
Inserting \eqref{deltas} in the last numerator of \eqref{linear} gives
$-\rho V y$, where
\begin{equation}
 V=4K-3H(1+H)=(1-H)(4+3H)-6\mu . \label{V}
\end{equation}
This quantity changes sign. A negative value on some shells requires an
estimate on the cost of moving them relative to their neighbors.

\subh{The free radial problem}
Write $z=\log(r/a)$ so $\dot y=\dd y/\dd z$. For $y$ regular at the
center and a free surface define
\begin{align}
 w&=A\rho r^3\sqrt D,\qquad u=\dot y+(1-H)y,\nonumber\\
 \calQ[y]&=\int_{-\infty}^{z_R} w\{k u^2+Vy^2\}\,\dd z,\qquad
 \calI[y]=\int_{-\infty}^{z_R} w\frac{D r^2}{A^2}y^2\,\dd z.
 \label{forms}
\end{align}
To verify the forms, multiply \eqref{linear} by
$A r^2\xi/\sqrt f$ and integrate in $\dd r$. The logarithmic derivative
of $Ar^2/\sqrt f$ is $2+B_0$ because $\dot f/(2f)=H-B_0$.
After one integration by parts the pressure term is
$\int (Ar^2/\sqrt f)u\,\Delta p_r\,\dd r$. The boundary term vanishes
at the center and by $\Delta p_r(R)=0$ at the surface.
The same calculation with an independent test displacement gives the
symmetric bilinear form by polarization.

For time dependence $e^{i\omega t}$ one obtains
$\omega^2\calI[y]=\calQ[y]$. Equivalently
$(\calI[\partial_t y]+\calQ[y])/2$ is conserved.
Here $\Delta p_r(R)=0$ is a natural condition on the operator domain.
The trace $y(R)$ is free in the form domain. One can start with smooth
regular displacements and close the form in the weighted norm once the
estimate on the next page is established. On each finite star the
coefficient of $u^2$ is positive and $w$ is asymptotic to a positive
constant times $r^3$ near zero. Cutting off bounded regular $y$ near zero
therefore has vanishing cost. No inner boundary support is used.

\subh{A test that defeats constant pressure ratios}
For an annulus with free faces, fixed enclosed central mass and constant $H>1$, choose $\xi$ proportional to $A$.
Then $u=0$ everywhere. In the present notation tangential causality gives
$K\le d$ whenever $K=\ell-\mu$, $\ell\le d$ and $\mu\ge0$.
Thus $V\le(1-H)(4+3H)<0$. This is the obstruction in \cite{mac}.
In a regular ball $A(0)>0$, so $\xi\propto A$ violates $\xi(0)=0$ and must first be regularized near the center. It then samples regions with $H<1$ as well. Cutting the displacement off at their boundaries
incurs a positive $u^2$ cost. We next bound that cost for every test.

\focus{The distinction is mechanical. A shell cut out and given two free faces
can move differently from the same shell embedded in a solid. In the solid,
a trial displacement must extend through both adjoining regions.}

\hd{07}{A positive bound for every displacement}
Put $s_0=1-H=\tau-\ee xP$. To keep track of the cost of changing $y$
between shells, complete a square with the auxiliary function
\[
 b=\tfrac72\ee(-1+2\cos\theta),\qquad
 B_1=2s_0-\dot w/w .
\]
This $b$ is a proof device. It never enters the matter action. Expanding
the square and integrating $2wby\dot y$ gives
\begin{equation}
 \calQ[y]=\int w\left[k(u-by/k)^2+\mathcal V y^2\right]\dd z
    +w_R b_R y_R^2,\qquad
 \mathcal V=V+B_1 b-\dot b-b^2/k .
 \label{square}
\end{equation}
The inner term vanishes since $w=O(r^3)$ and $y$ is regular. The outer term is nonnegative since
$\cos\theta_R\ge3/5$. The estimates below retain substantial slack. All
finite decimals in the proof estimates are exact rationals.

\subh{Cancellation on the nearly cylindrical region}
Where $x$ is close to one, $B_1$ is close to $-2$. The leading oscillatory
term of $V$ is $-7\ee xP$. Solving the corresponding first-order equation
for a periodic correction motivates $b$. In fact
\[
 -7\ee xP-3\ee-2b-\dot b=4\ee-14\ee\tau\cos\theta .
\]
From \eqref{density} and \eqref{forms},
\[
 B_1=-1-3H+2x-\frac{\dot N}N+\frac{3\dot H}D,\qquad
 |B_1+2|\le8\tau+43\ee .
\]
For the inequality use $|H-x|\le3\ee x$, $|\dot N/N|\le15\ee x$,
$D\ge1$ and $|\dot H|\le2.006\tau+6\ee$.
Since $V=7s_0-(5.4-3\ee)s_0^2-3\ee$ and
$s_0^2\le\tau^2+6\ee\tau+9\ee^2$, we obtain
\begin{align*}
 \mathcal V\ \ge{}&
 1.6\tau+4\ee-14\ee\tau-5.4(6\ee\tau+9\ee^2)\\
 &-10.5\ee(8\tau+43\ee)-(10.5\ee)^2/0.8\\
 \ge{}&1.4\tau+3\ee .
\end{align*}
Here $7\tau-5.4\tau^2\ge1.6\tau$ and $|b|\le10.5\ee$.

\subh{Conclusion}
By \eqref{metric} and \eqref{cut}, $D r^2/A^2\le
(3.006)^2 e^{4\sqrt2\ee}R^2/(1-e^{-4\pi})<10 R^2$. Thus
\begin{equation}
 \calQ[y]\ \ge\ 3\ee\int w y^2\,\dd z\
 \ge\ \frac{3\times10^{-4}}{R^2}\calI[y].
 \label{gap}
\end{equation}
The completed square also controls $\dot y$ in weighted $L^2$ since
$s_0$ and $b$ are bounded. The closed radial energy is positive and
excludes growing radial modes. Together with \eqref{length} and
\eqref{acoustic} this proves the radial assertion. \hfill$\square$

\hd{07 continued}{How to interpret the example}
\subh{A mechanical interpretation}
The radial pressure happens to vanish in equilibrium. If a shell is
compressed radially, it develops a restoring pressure proportional to
$k\rho$. Tangentially stressed regions can therefore exchange radial
forces with their neighbors. The profile of $H$ alternates between regions where
$V$ is negative and regions where $V$ is positive. Extending the same
displacement into the latter regions raises its energy. Equation \eqref{square} quantifies the cost of trying to
move just the softer portions.

At the same time, the oscillation has a bounded primitive in the lapse.
The metric still gives roughly equal travel times for successive doublings in radius. A larger star contains more such intervals.
The surface gravitational redshift stays fixed, the central density stays
fixed, and the central redshift grows. The stars increase in both mass
and radius. Their exterior geometries agree after rescaling by the mass.

\subh{Reproducible examples}
The table uses $Y=\arsinh(R/a)$ and the change of variable
$r=a\sinh v$. For example, the dimensionless quadrature is
\[
 \frac LR=\sqrt{D_R(1+a^2/R^2)}
  \int_0^Y\!\sqrt{D}\,\exp\{\ee[F(2\log\cosh v)-F(\theta_R)]\}\,\dd v.
\]
The last two columns are sampled minima along the radius. They illustrate
the role of the derivative term in the stability proof.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Cut $j$ & $R/a$ & $L/R$ & $\min V$ & $\min\mathcal V$\\
\midrule
2 & $8.2914\times 10^2$ & 21.0554 & $-0.02163$ & 0.00399\\
3 & $1.9182\times 10^4$ & 30.4669 & $-0.02284$ & 0.00385\\
4 & $4.4389\times 10^5$ & 39.8792 & $-0.02284$ & 0.00385\\
8 & $1.2729\times 10^{11}$ & 77.5284 & $-0.02284$ & 0.00385\\
20 & $3.0012\times 10^{27}$ & 190.4759 & $-0.02284$ & 0.00385\\
\bottomrule
\end{tabular}
\end{center}
\subh{Limits of the conclusion}
The material is an inverse design with an explicit dependence on comoving
position, soft shear in the tangent plane and a tangential longitudinal
speed close to light speed. Its interest is as a counterexample to a
universal bound. Whether a homogeneous isotropic solid in a strained
state could do the same is a separate question.

The theorem concerns a null travel time. Scattering phases, mode
excitation, dissipation and echo amplitudes require additional dynamics.
In particular the axial sector of a solid can contain shear waves
\cite{axial}. A long optical path alone gives no black-hole mimicry
theorem. The gap in \eqref{gap} is uniform in radius units. Nonlinear
stability and formation by collapse remain open. Each upward crossing
of $H=1$ gives a local minimum of $A^2/r^2$, hence stable null trapping.
Slow decay for test waves \cite{keir} is compatible with mode stability.

\hd{08}{A control at the same compactness}
\textbf{Proposition.} Each cycle $j\ge2$ supplies a second star
of the same material and the same $M/R$ with a negative radial energy
direction. Thus the phase at the free surface affects stability.

Choose instead $2\pi j+\pi\le\theta_R\le2\pi j+5\pi/4$, $j\ge2$.
Now $P$ decreases from 2 to zero, giving another crossing of
$H_R=1+\ee/4$. We have $R/a>2000$ and
$b_R\le-3.5(1+\sqrt2)\ee<-8\ee$.

\subh{A uniform expansion tests this cut}
Take $y=1$, so that $\xi=r$ is regular. This is a form trial with free
surface trace. If desired, one can enforce $u(R)=0$ by modifying the
derivative in a vanishingly thin outer layer, as in Appendix B.
In \eqref{square} the integrand after division by $w$ becomes
\[
 k s_0^2+V+(B_1-2s_0)b-\dot b\ \le\ 7.2\tau+4.6\ee .
\]
Indeed $k s_0^2+V\le7s_0-3\ee$ and
$|B_1+2-2s_0|\le10\tau+49\ee$. Use the same cancellation as on page 9,
now keeping the upper signs.

Up to a factor independent of $r$,
$w=r^2\sqrt{x}\,N D^{-3/2}\exp(-\ee F)$.
Consequently $w/w_R\le 6(r/R)^2$ everywhere and
$w/w_R\le 1.1(r/R)^2$ for $r\ge10a$. The latter follows from
$x\ge100/101$, $D\ge1+2(100/101)(0.997)$ and $|N-3|\le0.022$.
Integrating the two estimates gives
\[
 \int\frac{w}{w_R}\,\dd z<0.56,\qquad
 \int\frac{w\tau}{w_R}\,\dd z\le
 3\frac{a^2}{R^2}\log(1+R^2/a^2)<1.2\times10^{-5}.
\]
Thus $\calQ[1]/w_R<-8\ee+0.56(4.6\ee)+7.2(1.2\times10^{-5})<0$.
This proves the claim. \hfill$\square$

\subh{Direct numerical check of the radial equation}
For an independent numerical sign check, integrate \eqref{linear} with $y(0)=1$,
$-\Delta p_r/\rho\to k$ at the center and solve for $\Delta p_r(R)=0$.
For clarity, with $s=-\Delta p_r/\rho$ and $\lambda=\omega^2 R^2$, the system is
\[
 \dot y=s/k-(1-H)y,\quad
 \dot s=\left(V-\lambda\frac{Dr^2}{R^2A^2}\right)y
 -(2+H+B_0+\dot\rho/\rho)s.
\]
The table gives roots for which the numerical displacement has no sampled
node. No eigenvalue approximation enters either energy proof.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Cycle & $\omega^2 R^2$ on the rising crossing &
$\omega^2 R^2$ on the falling crossing\\
\midrule
2 & $+0.000675894$ & $-0.001525267$\\
3 & $+0.000663067$ & $-0.001526048$\\
8 & $+0.000663029$ & $-0.001526050$\\
\bottomrule
\end{tabular}
\end{center}
\hd{09}{What global mode stability means here}
\textbf{Theorem.} For each ball cut as in \eqref{cut}, there is no physical
linear mode $e^{\sigma t}$ with $\Re\sigma>0$, in either parity and at any
angular degree. We use the coupled Einstein and elastic equations from
\eqref{energy}, a freely moving surface and a vacuum exterior.

\subh{Class of modes}
We take perturbations regular in Cartesian coordinates at the center,
piecewise smooth through the interior and exterior, satisfying the linear
constraints, zero Lagrangian traction and matching of the induced metric
and extrinsic curvature of the material world tube. There is no surface action.

At infinity use isolated modes, modulo gauge. We require a representative
with sufficiently fast spatial decay for the integrations below. For example,
one can take the metric and its first derivatives exponentially decreasing
there before the change to maximal slicing. This includes outgoing growing
modes with the usual Schwarzschild asymptotics
$e^{\sigma(t-r_*)}$ times powers of $r$, where
$\dd r_*/\dd r=f^{-1}$. The gauge correction may have a decaying multipole tail.

The radial proof is complete in Section 7. The remaining proof covers
each spherical harmonic of degree $l\ge1$, including the exceptional dipole.
Spherical symmetry makes it independent of the azimuthal order.

\subh{Why another test is necessary}
Some phenomenological anisotropic pressure laws give unstable polar modes
\cite{lau}. A solid sets the perturbed stress through its constitutive law.
Karlovini and Samuelsson \cite{axial} developed the axial perturbation
equations. Le et al.~\cite{le} derive a polar system for a sheared
quasi-Hookean material and find no unstable modes in the models they
sample. Neither a local acoustic test nor a finite sample settles the
spectrum of the present material.

\subh{Plan of proof}
A time slicing removes the negative trace term in the kinetic energy.
The spatial constraint is harder. We reduce it on the whole slice,
keeping the exterior gravitational field. The odd part is then a sum of
squares. In the even part, one total derivative cancels across the surface.
A second, interior derivative gives a positive surface contribution.
A finite rational calculation bounds the bulk terms for all $l$ at once.

\focus{The conclusion is exclusion of exponentially growing linear modes.
It supplies neither a decay rate nor a nonlinear stability theorem.
The proof uses no time evolution or eigenfrequency truncation.}

\hd{10}{The dynamical part of the argument}
Choose spatial coordinates comoving with the labels, so $\delta X^I=0$.
Their rank permits this throughout the ball. Extend the coordinate change
across the surface with a cutoff in the exterior. The material domain now
ends at fixed coordinate $R$ while its induced geometry can change freely.
Write $h_{ij}$ for the background spatial metric, $a_{ij}=\delta h_{ij}$,
$B^i$ for the perturbed time shift and $\alpha$ for the lapse variation.
Use $\partial_t$ for time derivatives and dots only for $\dd/\dd z$.
Put
\[
 \kappa_{ij}=\frac{\partial_t a_{ij}-({\cal L}_B h)_{ij}}{2A},
 \qquad \kappa=h^{ij}\kappa_{ij}.
\]
For lapse $N_t$ and extrinsic curvature $K_{ij}$, the bulk ADM
Lagrangian is
\[
 \int N_t\left[\frac{{}^{(3)}R+K_{ij}K^{ij}-(\Tr K)^2}{16\pi}
 -\calE\right]\dd V .
\]
The quadratic action has integrand $\mathcal T(\partial_t a,B)
-\mathcal U(a)+\langle\alpha,\mathcal C(a)\rangle$.
Here $\mathcal C=0$ is the linearized scalar constraint.
With $\dd V$ the background spatial volume, the kinetic term is
\begin{equation}
 \mathcal T=\int A\left[
 \frac{\kappa_{ij}\kappa^{ij}-\kappa^2}{16\pi}
 +\frac{\rho}{2A^2}\big(|B_r|_{\rm orth}^2+d |B_T|_{\rm orth}^2\big)
 \right]\dd V .\label{kin}
\end{equation}
The first term follows since the background has zero extrinsic curvature. The second follows from
$g^{ij}=h^{ij}-B^iB^j/A^2$ to the needed order in the shift,
with the inverse spatial metric varied separately. The potential
$\mathcal U$ is the quadratic coefficient of
$\int A(\calE-{}^{(3)}R/(16\pi))\,\dd V$ with the perturbed spatial metric.
The ADM boundary term at infinity has zero quadratic contribution
for these decays. The static equations and matching make the first
variation zero. Hence nonlinear choices of spatial metric variables
give the same quadratic form.

\subh{Making the kinetic energy positive}
A gauge change generated by $\eta\partial_t$ leaves $a$ and the labels
unchanged and adds $-A^2\nabla\eta$ to the shift. The trace changes by
\[
 A^{-1}\operatorname{div}(A^2\nabla\eta)=
 (\Delta_h-4\pi(\rho+2p_t))(A\eta).
\]
We used the static lapse equation and $p_r=0$. This is the maximal-slicing
step familiar for perfect fluids \cite[Sec.~IV]{psw}. Here the potential is
nonnegative and bounded with a jump. For a decaying mode solve for zero
trace, matching the function and normal flux. The radial
operator on $\eta$ after multiplication by $r^2 A\sqrt D$ is
\[
 \partial_r(r^2 A^2 D^{-1/2}\partial_r)-l(l+1)A^2\sqrt D .
\]
Its regular and decaying homogeneous solutions are independent by integration
against the conjugate. They give the Green solution for a rapidly decaying source,
with a tail $O(r^{-l-1})$. Thus \eqref{kin} is nonnegative in this gauge.

\hd{11}{Why the sign of the static energy suffices}
Let $a,B$ now denote complex mode amplitudes. Use the Hermitian extensions
of the two forms. Test the spatial Euler equation against the conjugate of
$a$. The lapse term drops out since $\mathcal C(\bar a)=0$. In the kinetic
pairing the first argument is $(\sigma a,B)$ and the second is $(a,0)$.
The time derivative supplies another $\sigma$. The shift equation says
that the pairing against any pure shift vanishes, so the second argument
can be replaced by $(a,B/\sigma)$. This gives
\begin{equation}
 \sigma^2\,\mathcal T(a,B/\sigma)+\mathcal U(a)=0 .
 \label{mode}
\end{equation}
Here $\mathcal T(a,B/\sigma)$ means substituting $a$ in the velocity slot.
We use the weak equations on the whole slice. The free traction and
gravitational matching remove surface work. In particular the test
does not set the surface displacement to zero.

If $\mathcal U\ge0$ and the kinetic value is positive, \eqref{mode} makes
$\sigma^2$ real and nonpositive. If the kinetic value vanishes, the maximal
condition implies $\kappa_{ij}=0$ everywhere and $B=0$ in matter. Thus
$a=\mathcal L_{B/\sigma}h$. The spatial generator $-B/\sigma$ removes the
metric variation and shift without moving the material. With those variables
zero, the trace evolution equation reduces to
$(-\Delta_h+4\pi(\rho+2p_t))\alpha=0$. Regularity, matching and decay
give $\alpha=0$ by integration. This case is pure gauge.

\subh{Spatial geometry used below}
Throughout the rest of the proof set
\[
 W=\frac{Ar}{\sqrt D},\qquad \chi=4\pi r^2D\rho,\qquad
 \dot H=D(\chi-H),\qquad \dot W/W=D-\chi .
\]
In vacuum $\chi=0$, $H=M/(r-2M)$ and $D=1+2H$ as inside.
For the spatial metric use a radial lapse $n$, angular metric $\sigma_{AB}$
and radial shift $\beta^A$,
\[
 n^2\dd z^2+\sigma_{AB}(\dd x^A+\beta^A\dd z)(\dd x^B+\beta^B\dd z),
 \quad k_{AB}=(\dot\sigma_{AB}-\mathcal L_\beta\sigma_{AB})/(2n).
\]
Write $k_s=\Tr_\sigma k$. The radial Gauss identity, after one integration
by parts on the full slice, replaces the spatial scalar curvature in the lapse-weighted
integral by
\begin{equation}
 R_\sigma+k_s^2-k_{AB}k^{AB}+2H k_s/n .\label{gauss}
\end{equation}
Indeed the unintegrated terms include $-2n^{-1}(\partial_z-\mathcal L_\beta)
k_s-2n^{-1}\Delta_\sigma n$ and $-k_s^2-|k|^2$. The angular divergence
integrates to zero. The radial divergence is taken weakly across the
material boundary, including the curvature jump if one splits the integral.
There is no independent inner boundary term at $R$.

\hd{12}{The angular modes and the axial sector}
Use real unit-normalized harmonics $Y$ on the unit sphere with metric
$\Omega$ and covariant derivative $D_A$. Define
\[
 p=l(l+1)/2,\qquad T=p(p-1),\qquad
 V_A=D_A Y\quad\text{or}\quad V_A=\epsilon_A{}^{B}D_BY ,
 \qquad T_{AB}=(D_{(A}V_{B)})^{\rm TF}.
\]
The choices are polar and axial, respectively. From $\Delta_\Omega Y=-2pY$
and the unit sphere Ricci tensor one obtains
$\int |V|^2=2p$, $\int |T_{AB}|^2=2T$ by integration by parts.
For $l=1$ the tensor vanishes and $w$ below is dropped. Take
\[
 n=r\sqrt D\,e^{uY},\qquad \beta^A=\beta V^A,\qquad
 \sigma_{AB}=r^2 e^{2vY}\Omega_{AC}(\exp(2w T))^C{}_B .
\]
In the matrix exponential $T$ denotes the raised tensor. In scalar
coefficients $T=p(p-1)$. In the axial sector set $u=v=0$.
These variables span the spatial metric perturbation without imposing
a spherical gauge on its angular part.

\subh{Matter contribution}
In the radial and unit angular frame the normalized inverse metric of
Section 4 has blocks
\[
 B_{11}=e^{-2uY},\quad B_{1A}=-e^{-2uY}\beta V_A/\sqrt D,\quad
 B_{AB}=e^{-2vY}(e^{-2wT})_{AB}
       +e^{-2uY}\beta^2 V_A V_B/D .
\]
The spatial volume acquires the factor $e^{(u+2v)Y}$. Substitution in
\eqref{energy} gives the integrated quadratic coefficient of
$\calE e^{(u+2v)Y}/\rho$,
\[
 k u^2/2+2(K-q)v^2+2\mu T w^2+p g_* \beta^2/D .
\]
In particular, the shear costs include the effect of the initial stress.

\subh{Axial modes}
Write $8\pi\mathcal U=\int W E\,\dd z$ with the integral over both regions.
For the axial choice the area element and $k_s$ have no change, since
$D_A V^A=0$. The angular curvature integral is topological and the shear of
$k_{AB}$ contributes positively. Consequently
\[
 E=T(\dot w-\beta)^2+
 \chi\left(4\mu T w^2+2p g_* \beta^2/D\right)\ge0 .
\]
The scalar constraint is automatic by parity. For the axial dipole only
the last term survives. This suffices by \eqref{mode} even though the
vacuum contribution then vanishes.

\hd{13}{Polar perturbations on the whole slice}
Set $t_0=\dot v+p\beta$, $X=t_0-u$, $C=Dp+H-1$ and $J=D(p-1)$.
Here $X$ is the mean curvature amplitude up to normalization, distinct from the material
coordinates $X^I$. Through second order,
\[
 k_s=\frac2n\left(1+t_0Y-v\beta |D_A Y|^2\right).
\]
Its first variation is $2XY/(r\sqrt D)$. The linear shear with one index
raised is $(\dot w-\beta)T^A{}_B/(r\sqrt D)$. For the angular scalar
curvature density, the first variation divided by $\sqrt{\det\Omega}$
is $4(pv+Tw)Y$, by the double divergence formula for metric variations.
Its integrated second variation vanishes by Gauss--Bonnet.

Using \eqref{gauss} and the matter term on the preceding page gives
\begin{align}
 E={}&\chi[k u^2+(4-6\mu)v^2+4\mu T w^2+2p g_*\beta^2/D]\nonumber\\
 &-\tfrac D2[u^2+4p u v+4T u w+(2v-u)^2]\nonumber\\
 &-2(1+H)[(2v-u)t_0-2p\beta v]-t_0^2+T(\dot w-\beta)^2 .
 \label{raw}
\end{align}
For example the trace part $k_s^2/2+2H k_s/n$ contributes the
$(2v-u)^2$ term and the first two terms on the last line with the signs
shown. The sign of the gravitational terms alone is indefinite.

\subh{Scalar constraint and matching}
Before the integration by parts in \eqref{gauss}, the coefficient of $Y$
in $r^2D\,\delta({}^{(3)}R)/4$ is
\[
 -\dot X+(\chi-H-2)X+(C-\chi)u+J(v+pw).
\]
Since $\delta\rho=-\rho(u+2d v)Y$, the constraint becomes
\begin{equation}
 \dot X=(\chi-H-2)X+C u+2d\chi v+J(v+pw).
 \label{con}
\end{equation}
The surface has continuous angular metric and continuous first-order
$k_s$. Indeed, the change from the spatial to the world tube normal
adds a first-order tilt times the background slice extrinsic curvature,
which vanishes. Equivalently a jump in $X$ would insert a delta function in
\eqref{con} with no matching source in the comoving coordinates.
Thus $v,w,X$ are continuous wherever present. The density may jump.

\focus{Only these traces, together with $H,D,W$, enter the total derivative
that joins the two regions. No material displacement is clamped at $R$.}

\hd{14}{Removing the constraint}
We subtract $W^{-1}\dd(W\Pi)/\dd z$ from $E$ and call the result $E_0$.
The primitives below have matching traces. At the center their
amplitudes are bounded in a regular spatial gauge and $W=O(r)$. At
infinity the assumed falloff gives $W\Pi\to0$. Hence this operation
leaves the whole integral unchanged.

\subh{Dipole, $p=1$}
For $w=0$ use $\Pi=X^2/3-2(1+H)v^2$. Substituting
$\dot v=X+u-\beta$ and \eqref{con} into the derivative gives exactly
\begin{equation}
 E_0=\chi\left[ku^2+2g_*\beta^2/D-X^2/3-4dXv/3+4Kv^2\right].
 \label{dip}
\end{equation}
The vacuum term is zero. This treatment avoids dividing by $H$ at the center.

\subh{Higher multipoles, $p\ge3$}
Now $C\ge p-1$. Define
\[
 y=X/C,\qquad \psi=v+pw-y,\qquad
 m_1=\frac{p\chi(Dy+2dw)-(J+2d\chi)\psi}{C},\qquad n_1=\dot\psi-m_1 .
\]
Writing $X=Cy$ in \eqref{con} and then using $X=t_0-u$ gives
\[
 u=\dot y+(1-H)y+m_1,\qquad
 v=y+\psi-pw,\qquad \beta=\dot w+Dy-n_1/p .
\]
Choose $\Pi=(HC-J)y^2-2Jy\psi-2(1+H)v^2$. The remaining terms are
\begin{align}
 E_0={}&\chi\,[k u^2+2p g_* \beta^2/D+V_0]
          +\frac{p-1}{p} n_1^2+\frac{2J^2}{C}\psi^2 ,\label{reduced}\\
 V_0={}&(4-6\mu)v^2+4\mu T w^2-H(Dp+3H+1)y^2
       +2H^2p y w+2H(pw-\psi)^2\nonumber\\
       &+2[3HpD/C-(1+H)^2]y\psi
       -4dpJ w\psi/C+4dJ\psi^2/C .\nonumber
\end{align}
One way to check the cancellation is to keep $m_1$ formal. After
subtracting the derivative and $(p-1)n_1^2/p$, the gravitational part is
\begin{align*}
 &-H\chi(3Dp+3H+1)y^2-4H\chi p y w+2H\chi(pw-\psi)^2\\
 &\quad+2[HJ+(Dp-1)\chi]y\psi+2(HCy-J\psi)m_1 .
\end{align*}
Inserting $m_1$ yields \eqref{reduced}. In vacuum $m_1=-J\psi/C$,
so the two terms outside the bracket give a nonnegative exterior energy.

\hd{15}{One interior inequality for all degrees}
In the open interior put $\omega=\dd\log(W\chi)/\dd z$.
We write the two systems in the common form
\[
 \lambda\dot Z=\mathsf F U-\mathsf B Z,\qquad
 E_0/\chi=U^\trr\mathsf M U+Z^\trr\mathsf V Z,\qquad \mathsf M>0 .
\]
All matrices below are real. For complex amplitudes take the Hermitian
forms or add the real and imaginary energies.

\subh{Dipole variables}
Here $\lambda=1$, $Z=(X,v)^\trr$, $U=(u,\beta)^\trr$,
$\mathsf M=\diag(k,2g_*/D)$. Equations \eqref{con} and \eqref{dip} give
\[
 \mathsf F=\begin{pmatrix}3H&0\\1&-1\end{pmatrix},\quad
 \mathsf B=-\begin{pmatrix}\chi-H-2&2d\chi\\1&0\end{pmatrix},\quad
 \mathsf V=\begin{pmatrix}-1/3&-2d/3\\-2d/3&4K\end{pmatrix}.
\]

\subh{Higher multipoles}
Take $\lambda=1/\sqrt p$, $Z=(y/\lambda,pw,\psi/\lambda)^\trr$,
$U=(u,\beta,n_1)^\trr$ and
\[
 \mathsf M=\diag(k,2p g_*/D,(1-\lambda^2)/\chi),\quad
 \mathsf F=\begin{pmatrix}1&0&0\\0&1/\lambda&\lambda\\0&0&1\end{pmatrix}.
\]
With $b=D+(H-1)\lambda^2$, $j=D(1-\lambda^2)$, define the row
\[
 m_*=\frac1b\left(\lambda\chi D,\ 2d\chi\lambda^2,\
             -\lambda(j+2d\chi\lambda^2)\right).
\]
Then $m_1=m_* Z$ and the derivative equations on the preceding page give
\[
 \mathsf B=\begin{pmatrix}\lambda(1-H)&0&0\\D&0&0\\0&0&0\end{pmatrix}
            +\begin{pmatrix}1\\0\\-1\end{pmatrix}m_* .
\]
Define $\mathsf V$ by its quadratic form
$V_0+2j^2 Z_3^2/(\chi b)$ from \eqref{reduced}, substituting
$y=\lambda Z_1$, $w=\lambda^2 Z_2$ and $\psi=\lambda Z_3$.
No negative powers of $\lambda$ remain. The control matrices enter the residual through
\[
 \mathsf F\mathsf M^{-1}\mathsf F^\trr
 =\diag(1/k,D/(2g_*),0)+\frac{\chi}{1-\lambda^2}
 (0,\lambda,1)^\trr(0,\lambda,1).
\]
The continuous interval $0\le\lambda\le0.578$ therefore covers every
degree $l\ge2$, including the high frequency limit.

\hd{16}{The two matrix certificates}
For a symmetric matrix $P=P(H,\lambda)$ define
\begin{equation}
 \mathsf R=\mathsf V+\mathsf B^\trr P+P\mathsf B
 -\lambda(\omega P+\dot H P_H)
 -P\mathsf F\mathsf M^{-1}\mathsf F^\trr P .\label{res}
\end{equation}
Direct differentiation and completion of the square give
\begin{align*}
 W E_0={}&\frac{\dd}{\dd z}\left(\lambda W\chi Z^\trr PZ\right)\\
 &+W\chi\left(\left|U-\mathsf M^{-1}\mathsf F^\trr PZ\right|_{\mathsf M}^2+
 Z^\trr\mathsf R Z\right),\qquad |v|_{\mathsf M}^2=v^\trr\mathsf M v .
\end{align*}
Only the interior uses this step. For fixed degree the inner term vanishes
since $W\chi=O(r^3)$ and the amplitudes are bounded. For the dipole use
\[
 P=\frac1{20}\begin{pmatrix}7+4H&-6-11H\\-6-11H&4+27H\end{pmatrix}.
\]
For higher multipoles use
\[
 100P=\begin{pmatrix}65&45&-37\\45&130&-62\\-37&-62&176\end{pmatrix}
 +H\begin{pmatrix}19&60&37\\60&15&62\\37&62&-170\end{pmatrix}
 +\lambda\begin{pmatrix}-62&-69&-89\\-69&-72&-136\\-89&-136&109\end{pmatrix}.
\]
At $H_R=4001/4000$ the dipole matrix has positive leading minors.
For the larger matrix the three leading minors exceed $0.48,0.073,0.006$
at each of $\lambda=0,0.578$, by substitution. Since $P$ is affine in
$\lambda$, positivity on the segment follows by convexity.

\subh{Enclosing all radial coefficients}
The actual coefficients satisfy
\begin{align*}
 \chi&=(3+\delta)H/D,\qquad \dot H=D(\chi-H),\qquad |\delta|\le0.009 ,\\
 \omega&=3-H-6H(1-H)/D+eH,\qquad |e|\le0.031 .
\end{align*}
Indeed $\delta=N/G-3=2\ee x(P(\theta)+P_\theta/G)$, where $P(\theta)$
is the scalar of Section 3. Use $P(\theta)+P_\theta=4\sin\theta$ and
$G\ge0.997$ to get $|\delta|\le0.009 x$.
Logarithmic differentiation gives
$\omega=3+H-2x+\dot N/N-3\dot H/D$.
Thus $|e|\le0.021/0.997+0.027 x/D<0.031$ since $D\ge1+1.994x$.

\hd{17}{A finite check for infinitely many modes}
For the higher multipoles alone replace $1/\chi$ in the last term
$2j^2 Z_3^2/(\chi b)$ of $\mathsf V$ by $D/(3.009 H)$. This lowers the
matrix in quadratic-form order. Denote the resulting residual by
$\widehat{\mathsf R}$, leaving the dipole unchanged. In both cases this
matrix is now affine in $\delta,e$. It suffices to check
the four corners $(\pm0.009,\pm0.031)$.

Define $\mathsf S=2g_*D\,\widehat{\mathsf R}$ for the dipole and
$\mathsf S=2g_*D b(1-\lambda^2)\widehat{\mathsf R}$ otherwise. These
factors are positive. Let $D_i$ be the $i$th leading principal minor
of $\mathsf S$. In the larger matrix only entry $(3,3)$ has a possible
pole, removed by checking $H D_3$. We need $H>0$ only in the interior
away from the central endpoint.

\subh{Reproduction by rational arithmetic}
Expand each listed quantity as $\sum a_{ij}\lambda^i H^j$ after
cancellation. For the dipole fix $\lambda=1$ before expansion.
For bidegree $(n,m)$ the Bernstein coefficients on
$[0,0.578]\times[0,1.003]$ are
\[
 B_{kl}=\sum_{i=0}^k\sum_{j=0}^l a_{ij}
 \frac{\binom{k}{i}\binom{l}{j}}{\binom{n}{i}\binom{m}{j}}
 (0.578)^i (1.003)^j,
 \quad 0\le k\le n,\quad 0\le l\le m .
\]
The Bernstein basis is nonnegative and sums to one. The table gives
strict rational lower bounds across all four corners. Decimals are exact.
\begin{center}
\begin{tabular}{@{}llrrr@{}}\toprule
Sector & Test & $(n,m)$ & Coefficients per corner & Lower bound\\ \midrule
Dipole & $D_1$ & $(0,7)$ & 8 & 0.31\\
 & $D_2$ & $(0,12)$ & 13 & 0.11\\
Higher & $D_1$ & $(6,6)$ & 49 & 0.073\\
 & $D_2$ & $(12,12)$ & 169 & 0.003\\
 & $H D_3$ & $(18,19)$ & 380 & 0.00047\\ \bottomrule
\end{tabular}
\end{center}
These $4(8+13+49+169+380)=2476$ comparisons prove positive
definiteness by Sylvester's criterion. Convexity applies to the
\emph{matrix} at the corners, before taking determinants. Including the
positive surface term and the nonnegative exterior gives $\mathcal U\ge0$.
Together with the axial calculation, \eqref{mode} and Section 7, this
proves the theorem. \hfill$\square$

\hd{18}{What a different material would have to do}
Can one remove the explicit dependence on the material label while keeping
the same equilibrium? We first allow a smooth local hyperelastic
response with tangential isotropy and the same equilibrium profiles.
Return to the radial variables and weight $w$ of Section 6.

\subh{Allowing a mixed modulus}
At fixed label, let $k,\ell,\mu$ now denote the alternate moduli and
$K=\ell-\mu$. Write
\[
 -\Delta p_r/\rho=k u+2b y,\qquad
 -\Delta p_t/\rho=(b+q)u+2K y .
\]
The difference $q$ between off-diagonal entries follows by commuting
mixed derivatives of the energy in the logarithmic inverse stretches
and differentiating $p_i=\partial_{\log n_i}\calE-\calE$.
The mass constraint is unchanged. Integrating \eqref{linear} against the
displacement as in Section 6 gives
\begin{equation}
 \calQ=\int w\{k u^2+4b u y+[4K-3H(1+H)]y^2\}\,\dd z .
 \label{generalq}
\end{equation}
Indeed the radial stress contributes $(ku+2by)u$, and the tangential
force contributes the second $2buy$.

\subh{A necessary tangential speed}
For tangential longitudinal and in-plane transverse speeds $c_L,c_T$,
$K=d(c_L^2-c_T^2)$ by the principal moduli relations
\cite{review,mac}. In fact, for $Q_{ij}=\rho^{-1}\partial p_i/\partial\log n_j$,
one has $d c_L^2=Q_{22}$, $2d c_T^2=Q_{22}-Q_{23}$ and
$2K=Q_{22}+Q_{23}$. Choose $y=A/r$, with $u=0$. Cutting it off on
$[0,\eta]$ with a smooth transition on $[\eta,2\eta]$ costs $O(\eta)$
in \eqref{generalq}, since $w=O(r^3)$ and the moduli are bounded at the
center. Thus radial stability requires
\begin{equation}
 \left\langle 4d(1-c_L^2+c_T^2)\right\rangle
 \le\left\langle 7(1-H)-3(1-H)^2\right\rangle ,
 \qquad \dd\nu=A^3\rho\sqrt D\,\dd r .
 \label{speedtest}
\end{equation}
Brackets denote averages under $\nu$. The trial is the zero-radial-strain
test of \cite{mac}, here justified by regularization in a solid ball.
The right side is fixed entirely by the geometry. The test even allows
a nonzero mixed modulus. It constrains a weighted average and permits
slower propagation in some regions.

\focus{On the rising sequence a ceiling $c_L\le0.999$ throughout the
star is incompatible with radial stability for all sufficiently large cuts.
This restriction concerns the specified geometry.}

\hd{19}{Why nearly luminal response matters}
Here is a quantitative proof of the speed restriction. Set
$\theta_R=2\pi j+\phi_j$. Then $\phi_j\to\phi$ on the increasing branch,
with $P(\phi)=1/4$ and $P_\theta(\phi)=\sqrt{127}/4$. In the coordinate
$s=\theta_R-\theta$, after removing constants independent of $s$, the
measure in \eqref{speedtest} is
\[
 e^{-s}\frac{N}{3\sqrt x}(3/D)^{3/2}e^{-3\ee F}\,\dd s,\qquad
 0<s<\theta_R .
\]
For $0\le\theta\le1$ its mass is $O(e^{-\theta_R})$ since
$x^{-1/2}=O(\theta^{-1/2})$. Elsewhere it is bounded by a constant
times $e^{-s}$. Dominated convergence applies to bounded geometric
functions having the indicated pointwise limit.

In the limit $x=1$, $H=1+\ee P(\phi-s)$.
The factor multiplying $e^{-s}$ lies between $0.98$ and $1.02$, since
$|N-3|\le0.022$, $|D-3|\le0.006$ and $|F|\le\sqrt2$.
Before inserting this factor, the first harmonic has integral
\[
 \int_0^\infty e^{-s}P(\phi-s)\,\dd s
 =\frac{P(\phi)-P_\theta(\phi)}2=\frac{1-\sqrt{127}}8 .
\]
Putting the factor back changes the unnormalized integral by at most
$0.02\cdot3$. Dropping the negative square in \eqref{speedtest} therefore
gives the necessary condition
\[
 \limsup_{j\to\infty}
 \frac{\langle 4d(1-c_L^2+c_T^2)\rangle}{\langle 4d\rangle}
 \le\frac{7\ee[(\sqrt{127}-1)/8+0.06]}{0.98(4+2\cdot0.997)}
 <0.00161 .
\]
When $c_T^2\ge0$, this implies
$\liminf_j\sup_{r\le R_j} c_L(r)\ge\sqrt{1-0.00161}>0.999$.
The estimate applies along any unbounded subsequence of stable cuts,
even with a different constitutive law for each member.

\subh{Two distinctions}
The actual law in Section 4 has a uniform strict speed margin by
Section 5. Its tangential longitudinal squared speed can be very close to
one. The inequality above explains why reducing that speed substantially
would require changing the equilibrium. No universal speed threshold for
all anisotropic stars follows.

Similarly, a small central lapse is compatible with a regular center for
each member. The limit $j\to\infty$ is a sequence of increasingly large
bodies. Its limiting redshift need not describe a single regular object.

\hd{20}{Can a homogeneous solid hold this profile?}
\textbf{Proposition.} A spherical hyperelastic solid with flat Euclidean
reference metric, a regular equivariant material map and an energy depending
only on the principal inverse stretches cannot support the same equilibrium
profiles at the rising cuts with both $0\le k\le1$ and nonnegative radial
energy. Here the stored energy has no explicit dependence on material radius.
The assertion allows different incremental moduli from Section 4.

\subh{The compatibility equations}
Let $s(r)>0$ be the reference radius, $s'>0$, with
$s(r)/r$ tending smoothly to a positive constant at the center. In these
coordinates \cite{review} the radial and tangential inverse stretches are
\[
 n_r=s'/\sqrt D,\qquad n_t=s/r,\qquad
 v=\dd\log n_t/\dd z,\qquad J=\dd\log n_r/\dd z,\qquad e_\rho=\dot\rho/\rho .
\]
Homogeneity means that along the equilibrium curve the same derivatives
control the background gradients and the perturbations. Thus
\begin{align*}
 e_\rho&=J+2dv,\qquad 0=kJ+2bv,\\
 \dot q+qe_\rho&=(b+q)J+2Kv .
\end{align*}
The middle equality differentiates the vanishing radial pressure. Wherever
$v\ne0$, elimination gives
\[
 b=-\frac{kJ}{2v},\qquad
 K=qd+\frac{\dot H}{4v}+\frac{kJ^2}{4v^2}.
\]
Consequently the integrand of \eqref{generalq} divided by $w$ becomes
\begin{equation}
 k\big[u-(J/v)y\big]^2+\big[-HD+\dot H/v\big]y^2 .
 \label{hom}
\end{equation}
The negative term will dominate on the outer part of the ball.

\subh{The strain is constrained by the geometry}
Set $\delta_r=\dot H/D$ and $b_0=1/(1+v)=s/(rs')$.
Since $n_r=n_t(1+v)/\sqrt D$, we have
$J=v+\dot v/(1+v)-\delta_r$. It follows that
\[
 \dot b_0=(3+H)-\omega b_0,\qquad
 \omega=3+H+e_\rho+\delta_r=3+H-2x+\dot N/N-3\delta_r .
\]
Here $\omega$ is the same weight derivative as in Section 16, since
$W\chi=4\pi w$. The center value of $b_0$ is one. The large-radius
estimate below needs no central bulk-modulus assumption.

\hd{21}{A destabilizing trial in the outer layers}
The bounds in Section 3 give $\delta_r<0.28$ globally. Indeed
$2x(1-x)/(1+2x)\le 2-\sqrt3$, and replacing $1$ by $G$ in $H=xG$
increases this contribution by a factor at most $1.003$, with
$2\ee x^2 P_\theta/D\le0.006$. Hence $\omega>1.14$, using
$H\ge0.997x$. Comparison in the equation for $b_0$ gives $0<b_0\le4$.

For $r\ge10a$, $x\ge100/101$ gives $|\delta_r|<0.009$ and
$\omega>1.94$. Furthermore
\[
 |3+H-2\omega|\le3(1-x)+0.003+0.030+0.054<0.118 .
\]
Integrate the equation for $b_0-2$ over at least a decade in radius.
For $r\ge100a$ it gives
\[
 |b_0-2|\le 2\cdot10^{-1.94}+0.118/1.94<0.09 .
\]
In this region $-0.523<v<-0.476$, $|\delta_r|<0.0021$,
$|e_\rho+2|<0.024$ and $|1-H|<0.004$. In particular
\[
 0<J/v=e_\rho/v-2d<1.27,\qquad -HD+\dot H/v<-2.95 .
\]

\subh{The test and its cost}
Choose $y=0$ through $100a$, then
$y=\log(r/(100a))/\log3$ up to $300a$, then $y=1$ through the free
surface. It belongs to the form domain by smoothing the corners.
On its support the two terms $\dot y$ and $(1-H-J/v)y$ have opposite
weak signs, so $|u-(J/v)y|\le1.28$. With $k\le1$, the expression
\eqref{hom} is bounded above by $1.64$ in the transition and by
$-1.31$ in the outer region.

By the formula for $w$ in Section 8,
$0.9(r/R)^2\le w/w_R\le1.1(r/R)^2$ on this support.
Every rising cut has $R>700a$ by \eqref{cut}. Integration now gives
\[
 \frac{2\calQ[y]}{w_R}\le
 1.64(1.1)(300/700)^2-1.31(0.9)\big[1-(300/700)^2\big]<0 .
\]
This proves the proposition. \hfill$\square$

\focus{Grading matters for this equilibrium even if the entire elastic
response is redesigned. The proof makes no assertion about all other
homogeneous solids, other equilibrium profiles or curved reference metrics.}

\hd{Appendix A}{A local check at the free surface}
Bulk wave speeds alone can miss a surface instability. Here we check
the principal elastic energy with coefficients frozen at the surface, in
a flat half-space. This separate calculation uses physical displacements,
so the free trace is included. Curvature, background gradients and metric
perturbations are outside this local test.

\subh{Static energy in the material frame}
Let $I+M$ be a spatial deformation gradient in locally normalized reference
coordinates. The energy per initial volume is
$\det(I+M)\calE$ with $B=(I+M)^{-1}(I+M)^{-\trr}$. Through second order,
\[
 E=-\tfrac12(M+M^\trr)+
 \tfrac12\{M^2+(M^\trr)^2+MM^\trr\}.
\]
For a plane deformation in the normal and one tangent direction, the Hessian
of this volume energy divided by the background $\rho$ has quadratic form
\[
 k M_{11}^2+\ell M_{22}^2+c M_{12}^2+g_* M_{21}^2+2g_*M_{12}M_{21}.
\]
This follows by expanding \eqref{energy} with the determinant included.
The linear term in the normalized energy is $-q M_{22}$, a tangential
divergence. Normalize a nonzero tangential wave number to one by dilation.
Use normal coordinate $s<0$ and tangential coordinate $t_1$. For displacements
$U(s)\cos t_1$, $W(s)\sin t_1$, integration over a period gives, up to
a positive factor,
\[
 \int_{-\infty}^0 \left[k U'^2+\ell W^2+c U^2+g_* W'^2-2g_*UW'\right]\dd s.
\]
The other phase pair is equivalent. The transverse polarization has
integrand $g_*|Z'|^2+\mu|Z|^2$. Zero tangential frequency gives just the
positive normal derivative terms.

\subh{An exact boundary estimate}
For $p=(U,W)^\trr$ define
\[
 D_0=\diag(k,g_*),\quad C_0=\begin{pmatrix}0&0\\-g_*&0\end{pmatrix},
 \quad T_0=\frac1{100}\begin{pmatrix}34&-51\\-51&80\end{pmatrix}.
\]
Completing a square rewrites the plane integral as
\[
 \int_{-\infty}^0
 \left\{\big|D_0^{1/2}p'+D_0^{-1/2}(C_0-T_0)p\big|^2
              +p^\trr S_0p\right\}\dd s+p(0)^\trr T_0p(0),
\]
where $S_0=\diag(c,\ell)-(C_0-T_0)^\trr D_0^{-1}(C_0-T_0)$.
The determinant of $T_0$ is $119/10000$. Substitution of
$H_R=4001/4000$ gives $(S_0)_{11}>3/1000$ and
$\det S_0>9/10000$ by rational arithmetic. Both matrices are positive
definite. This controls the frozen half-space energy with unrestricted
boundary values, ruling out an exponentially growing elastic surface mode
of this principal problem. Sections 9--17 treat finite wavelengths including gravity.

\hd{Appendix B}{The fluid bound without a density cap}
\textbf{Proposition.} Consider a regular static isotropic perfect-fluid
star with $0\le p\le\rho$, smooth interior, $f>0$, free surface $p(R)=0$,
and a Schwarzschild exterior. Assume $0\le c_{\rm ad}^2\le1$ and a
nonnegative adiabatic radial form. Then $L<6.99R$. The proof uses no
monotonicity or upper bound on $\rho$ relative to its interior average.
We make no sharpness claim.

\subh{B.1\quad What radial stability supplies}
Use symbols local to this appendix,
\[
 x=2m/r,\quad f=1-x,\quad u=8\pi r^2\rho,\quad v=8\pi r^2p,\quad
 H=\frac{x+v}{2f},\quad E=\frac{r}{A\sqrt f}.
\]
The mass and hydrostatic equations give
\begin{equation}
 \dot x=u-x,\qquad \dot v=2v-(u+v)H,\qquad
 \dot A/A=H,\qquad \dot E/E=1-H+\frac{u-x}{2f}.
 \label{ftov}
\end{equation}
Thus pressure is nonincreasing. Since $\rho(s)\ge p(s)\ge p(r)$ for
$s\le r$, integration gives $v\le3x$. We have $u\ge v$ with no upper
restriction on $u$ in the proof.

For $\zeta=r^2\xi/A$, the standard radial pulsation numerator
\cite[eqs.~(13)--(17)]{kr} is
\[
 \mathcal P[\zeta]=\int_0^R\frac{(\rho+p)A^3}{r^2\sqrt f}
 \left[c_{\rm ad}^2(\zeta')^2-
 \left(H^2+4H-\frac vf\right)\frac{\zeta^2}{r^2}\right]\dd r .
\]
Modify the $r/A$ trial \cite[Appendix B]{shibata} by a function of the
isotropic compactness variable $b^2/f$ of Karageorgis and Stalker
\cite[eq.~(5.14)]{ks}. Put
\[
 g=x+v,\qquad b=2-x+v,\qquad V=1-2f/b^2,\qquad \xi=rV/A .
\]
The crucial cancellation is $\dot V=2(4fv-g^2)/b^3$, independent of $u$
by \eqref{ftov}. The trial is regular. A nonzero surface value of
$(\rho+p)c_{\rm ad}^2$ can be handled by multiplying $\zeta'$ by a
smooth cutoff on $[R-\eta,R]$ and integrating from zero. The derivative
stays bounded and the form error tends to zero for each fixed star.

Replacing $c_{\rm ad}^2$ by unity increases the derivative term. Consequently
\begin{align}
 0\le8\pi\mathcal P[\zeta]&\le\int_0^R E J\,\dd r/r,\nonumber\\
 J&=(u+v)\left\{[(3-2H)V+\dot V]^2-(H^2+4H-v/f)V^2\right\}.
 \label{fluidI}
\end{align}
Only this single trial inequality is needed below.

\hd{Appendix B continued}{A certificate on an unbounded density range}
\subh{B.2\quad The multiplier}
Let $P=\sum P_{ij}x^i v^j$ with rows and columns starting at zero. Use
\[
 (P_{ij})=\begin{pmatrix}
 1374&9272&-15604&9351&-805&-1466\\
 7030&-43469&72136&-32749&3041&0\\
 -15874&56307&-80000&17672&0&0\\
 -210&-8843&17098&0&0&0\\
 12385&-14959&0&0&0&0\\
 -4713&0&0&0&0&0
 \end{pmatrix},\qquad F=\frac{P}{1000f}.
\]
For $\lambda=1092/1000$ it suffices to verify
\[
 \frac1E\frac{\dd(EF)}{\dd\log r}>1+\lambda J,\qquad F(x,0)<6.99f .
\]
Indeed $EF\to0$ at the center and $E(R)=R/f(R)$. Integrating and using
\eqref{fluidI} gives $L\le L+\lambda\int EJ\,\dd\log r
<R F(x_R,0)/f_R<6.99R$.

\subh{B.3\quad Integer polynomials}
Define $U=b(b^2-2f)$ and $Y=2(4fv-g^2)$. Thus $b^3 V=U$ and
$b^3\dot V=Y$. Clearing denominators gives
\begin{align*}
 I={}&[3g^2-28fg+36f^2-4xf]U^2+8f(3f-g)UY+4f^2Y^2,\\
 D={}& b^6\big[(4-12x-2v+6u)P+4f(u-x)P_x\\
 &\qquad +(8fv-2(u+v)g)P_v-4000 f^2\big]-1092(u+v)I,\\
 T={}&6990 f^2-P(x,0).
\end{align*}
The first inequality has residual $D/(4000 f^2 b^6)$ and the second
has residual $T/(1000 f)$. Check $D|_{u=v}$, $\partial_u D$ and $T$
after substituting $v=3xt$ on the unit square in $x,t$. Positivity of
the first two gives $D>0$ for every $u\ge v$ by affinity.

\subh{B.4\quad Reproducing the three sign tests}
Convert to tensor Bernstein coefficients as in Section 17 with both upper
endpoints one and the same degree $n$ on both axes. If all coefficients
are positive, accept the box. Otherwise halve both axes and recurse on
all four children. To halve a row, average neighboring entries repeatedly.
The left edges give the left child and the reversed right edges give the
right child. Repeat for the columns. Exact arithmetic gives
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Polynomial & $n$ & Accepted boxes & Maximum depth & Least coefficient\\ \midrule
$D|_{u=v}$ &12&55&7&64\\
$\partial_u D$&11&103&7&$3952715/473088$\\
$T$&5&22&3&$4059/20480$\\\bottomrule
\end{tabular}
\end{center}
Strict positivity on all boxes proves the proposition. \hfill$\square$

\hd{Conclusion}{What the comparison establishes}
The perfect-fluid bound uses a single admissible displacement. Hydrostatic
balance controls pressure even when the density rises locally. The factor
$V$ in Appendix B removes the local density from its own radial derivative.
As a result, the remaining inequality only has to increase with density
at fixed compactness and pressure. No upper cutoff on density is needed.

The elastic example changes the stress response. A displaced shell
develops radial stress even though its equilibrium radial pressure
vanishes. The outer cut selects the sign of a term in the radial energy.
Section 8 shows that moving the cut to a different phase can destroy
stability while leaving the dimensionless exterior geometry unchanged.
The global calculation adds two tests unavailable from local wave speeds.
It accounts for angular strain and for the energy of the perturbed
exterior metric.

\subh{Limits of the result}
The comparison concerns an unbounded dimensionless optical radius at fixed
compactness. The stars grow in both mass and radius. The construction
does not give a family at fixed absolute mass under the same material law.
Nor does it identify the best fluid constant. The obstruction to a homogeneous
replacement fixes the background profiles, and the speed test is a necessary
condition on those same profiles.

The isolated-mode calculation assumes regular solutions of the linear
equations. It does not construct the full initial-boundary value evolution,
exclude secular growth in every norm, or show that these bodies form from
collapse. A prediction for an echo amplitude or a wave-packet delay would
also need a scattering problem and a specified incident field.

\subh{A short route to checking the calculation}
The two exact sign tests can be reproduced from Sections 15--17 and
Appendix B. For a separate check of the physical reduction, start at
the full ADM action, vary the lapse before angular integration and recover
\eqref{con}. Then insert the variables of Section 14 directly into
\eqref{raw}. The matching of $X,v,w$ is essential. Applying the
interior derivative of Section 16 first would obscure the vacuum term.

\subh{Contributions and verification}
{\small Aiden Smith posed the question and directed the investigation.
OpenAI Codex (GPT-6) performed the literature searches, developed the
construction and proofs, wrote and ran the symbolic and numerical checks,
and drafted and typeset the text. Numerical searches suggested the matrix and polynomial certificates. Their sign checks use exact arithmetic. Tools included Python, SymPy, NumPy, SciPy and CVXPY. No formal proof-assistant verification
or independent human review is claimed. Reference years denote preprints.}

\hd{End matter}{References}
\begingroup
\makeatletter\def\section{\@ifstar\@gobble\@gobble}\makeatother
\fontsize{9.1}{10.65}\selectfont

\endgroup
\end{document}